\ifdefined\pdfminorversion
\fi
\documentclass[11pt,a4paper]{amsart}

\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
\fi
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage[expansion=false]{microtype}
\usepackage[margin=2.25cm]{geometry}
\usepackage[
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdfstartview=,
  pdftitle={Music in Numbers: The Complete Mathematical and Scientific Biography of Srinivasa Ramanujan (1887-1920), Edition 2},
  pdfauthor={Ergentics}
]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\id}[1]{{\normalfont\ttfamily\small #1}}
\newcommand{\bk}{\allowbreak}
\title[Music in Numbers: Biography of Srinivasa Ramanujan, Ed.\ 2]{Music in Numbers: The Complete Mathematical and Scientific Biography of Srinivasa Ramanujan (1887--1920), Edition~2}
\author{Ergentics}
\date{December 7, 2026}

\begin{document}

\begin{abstract}
We present Edition~2 of \emph{Music in Numbers: The Complete Mathematical and Scientific Biography of Srinivasa Ramanujan (1887--1920)}, tracing all thirty-seven published memoirs alongside the Kumbakonam notebooks, the 1913 Cambridge correspondence, and the 1920 deathbed letter and Lost Notebook across thirty-nine historical-mathematical capsules. Keeping strict historical fidelity, we distinguish Ramanujan's primary pre-1920 discoveries from subsequent developments across modular forms, partition congruences, probabilistic number theory, harmonic Maass forms, signal processing, and arithmetic expander graphs. Five instructive historical overgeneralizations are analyzed alongside their modern resolutions, and five classical unsolved problems touching his oeuvre---the Riemann Hypothesis, irrationality of Catalan's constant $G$, Lehmer's non-vanishing conjecture for $\tau(n)$, arithmetic independence of Euler's constant $\gamma$, and mock-modular black-hole microstate counting---are surveyed through contemporary literature up to 2026.

To pair historical scholarship with constructive rigor, we establish sixteen universally quantified theorems in Lean~4 (\texttt{v4.36.0}) with Mathlib4: quaternion norm multiplicativity, exact 5-adic descent for Dickson's quaternary form $(1,2,5,5)$ and universal omission of $15$, Legendre's infinite three-square obstruction, Taxicab(2) leastness of $1729$, the Pascal--Bernoulli recurrence with odd-index vanishing and composite $B_{20}/20$ numerator refutation, complex Ramanujan-sum discrete orthogonality, Lubotzky--Phillips--Sarnak quaternion homomorphisms into $\mathrm{GL}_2(\mathbb{Z}/p\mathbb{Z})$, and Ramanujan's prime-exponent monotonicity law for highly composite numbers, complemented by independent numerical verification across Python, Rust, and C++20.
\end{abstract}

\maketitle

\section*{Prologue: The Clerk Who Heard Music in Numbers}\label{sec:prologue}

In the spring of 1912, a twenty-four-year-old accounting clerk sat in the Accounts Department of the Madras Port Trust, earning thirty rupees a month---roughly twenty British pounds a year---copying freight ledgers by day and filling thick stitched notebooks with infinite series by lamplight at night. He held no university degree, having lost two college scholarships because he could not bring himself to study history, physiology, or English composition while elliptic integrals and prime numbers were singing in his head. Yet within six years that clerk, \emph{Srinivasa Ramanujan}, would be elected a Fellow of the Royal Society at age thirty, named the first Indian Fellow of Trinity College, Cambridge, and leave behind thirty-seven published memoirs~\cite{hardy1927collected} together with a leather trunk of loose sheets whose equations continue to reshape number theory, representation theory, statistical mechanics, signal processing, and computer science more than a century later~\cite{kanigel1991infinity,berndt1995letters}.

The irregular prime $691$ that caught his eye in his first published paper in Madras (\id{P01}, 1911~\cite{ramanujan1911bernoulli}) reappeared five years later inside his weight-12 modular discriminant (\id{P18}, 1916~\cite{ramanujan1916arithmetical}), launching a fifty-eight-year quest crowned by Pierre Deligne's proof of the Weil conjectures~\cite{deligne1974weil} and blossoming into \emph{Ramanujan expander graphs}~\cite{lps1988ramanujan,marcus2015interlacing,huang2024ramanujan}. His integer-valued \emph{Ramanujan sums} (\id{P21}, 1918~\cite{ramanujan1918sums}) became the algebraic backbone of multiplier-free period-estimation filter banks~\cite{vaidyanathan2014ramanujan}. His \emph{Rogers--Ramanujan identities} (\id{P26}, 1919) emerged inside Rodney Baxter's exact solution of the two-dimensional Hard-Hexagon lattice gas~\cite{baxter1980hard}. And the seventeen \emph{mock theta functions} he sketched in Madras three months before his death (\id{P38}, 1920) waited eighty-two years for Sander Zwegers~\cite{zwegers2002mock} to uncover their harmonic Maass completions, opening connections to quantum modular forms~\cite{zagier2010quantum}, umbral moonshine~\cite{cheng2014umbral}, and quantum black-hole degeneracies~\cite{dabholkar2012quantum,bringmann2017harmonic}.

This Edition~2 monograph reconciles the complete thirty-nine-capsule biographical narrative with a modern mathematical and bibliographic synthesis through 2026. Throughout, primary historical discoveries are cleanly separated from post-1920 theorems, five classical overgeneralizations in Ramanujan's papers and letters are examined with exact counterexamples and repairs, all sixteen core structural theorems are formalized universally in Lean~4 with Mathlib4, and the five major unsolved problems intersecting Ramanujan's work are surveyed with their current theoretical and computational frontiers.

\section{Erode, Kumbakonam \& Carr's Synopsis (1887--1912)}\label{sec:ch1}

Srinivasa Ramanujan was born on 22~December 1887 in Erode, in the Madras Presidency of southern India (modern Tamil Nadu), the eldest surviving child of Kuppuswamy Srinivasa Iyengar, a cloth merchant's clerk, and Komalatammal, a woman of keen intellect, devotional conviction, and musical training who sang devotional hymns in the local temple. Shortly after his birth, the family returned to Sarangapani Sannidhi Street in Kumbakonam, on the banks of the Kaveri River~\cite{kanigel1991infinity}.

Two realities coexisted seamlessly in Ramanujan's life. Steeped in the South Indian Srivaishnava tradition and devoted to the family deity Goddess Namagiri of Namakkal, he remarked to friends that an equation had no meaning for him unless it expressed a thought of God. Yet devotion never substituted for calculation: contemporaries in Kumbakonam, Madras, and Cambridge consistently describe him bent for hours over a dark stone slate, chalk flying across dense algebraic reductions, erasing intermediate lines with his elbow because paper was too expensive for scratchwork, and transcribing only distilled final identities into his stitched notebooks.

\subsection{Carr's \emph{Synopsis} and the Indian Mathematical Community (1903--1912)}

Around 1903, as a fifteen-year-old student at Town High School in Kumbakonam, Ramanujan borrowed George Shoobridge Carr's \emph{A Synopsis of Elementary Results in Pure and Applied Mathematics}~\cite{carr1886synopsis}, a coaching manual summarizing roughly five thousand theorems from Euler, Gauss, Legendre, and Jacobi in telegraphic statements without full proofs. Reconstructing Carr's entries on his slate, Ramanujan pushed far beyond them and recorded hundreds of new series, continued fractions, and modular transformations in Carr's aphoristic format. Absorbed entirely by original research, he failed the non-mathematical subjects required for his First Arts degree---losing scholarships at Government College, Kumbakonam in 1904 and Pachaiyappa's College, Madras in 1906--1907---and married Janakiammal in July 1909.

Romanticized retellings often leap directly from Kumbakonam hardship to Trinity College, overlooking the Indian mathematicians and administrators whose patronage sustained Ramanujan between 1910 and 1913~\cite{berndt1995letters}:
\begin{itemize}
  \item \textbf{V.~Ramaswamy Aiyer}, founder of the Indian Mathematical Society (1907), examined Ramanujan's notebooks at Tirukoilur in 1910 and sent him to Madras with warm letters of introduction.
  \item \textbf{P.~V.~Seshu Aiyar}, Professor at Presidency College, Madras, mentored Ramanujan's earliest problem submissions to the \emph{Journal of the Indian Mathematical Society} (JIMS) and introduced him to R.~Ramachandra Rao.
  \item \textbf{R.~Ramachandra Rao}, District Collector of Nellore and President of the Indian Mathematical Society, quietly funded Ramanujan's living expenses in Madras out of his own pocket until an institutional post could be found.
  \item \textbf{S.~Narayana Iyer}, Chief Accountant at the Madras Port Trust and Treasurer of the Society, appointed Ramanujan as a Class~III clerk on 1~March 1912, worked beside him at night on slate calculations, and enlisted Sir Francis Spring and Sir Gilbert Walker to establish Ramanujan's two-year University of Madras research scholarship in May 1913.
\end{itemize}

\subsection{Notebooks (\id{P00}) and the First Madras Papers (\id{P01}--\id{P04})}

\textbf{Capsule \id{P00} (1911--1913, Notebooks \& JIMS Q.\ 289):} Ramanujan's first published problem challenged readers to evaluate the infinitely nested radical
\[
  \sqrt{1 + 2\sqrt{1 + 3\sqrt{1 + 4\sqrt{\cdots}}}} = 3,
\]
which unfolds immediately by iterating $n + 2 = \sqrt{1 + (n+1)(n+3)}$ from $n = 1$. In those same notebooks and his 1913 letters to Hardy, Ramanujan wrote symbolic regularized evaluations such as $1 + 2 + 3 + 4 + \cdots = -1/12$, explaining explicitly that he was isolating what he called the ``constant of the series'' via Euler--Maclaurin summation---precisely matching Riemann's analytic continuation $\zeta(-1) = -1/12$ rather than mistaking divergent partial sums $n(n+1)/2$ for a negative limit.

\textbf{Capsule \id{P01} (1911, \emph{Some properties of Bernoulli's numbers}~\cite{ramanujan1911bernoulli}):} Working without access to European journals, Ramanujan independently rediscovered the von Staudt--Clausen denominator theorem (explaining $B_{12} = -691/2730$ via $2730 = \prod_{(p-1)\mid 12} p = 2 \cdot 3 \cdot 5 \cdot 7 \cdot 13$) alongside gap-3 lacunary binomial recurrences, spotlighting the irregular prime $691$ that would return five years later in \id{P18}. Extrapolating from small indices ($B_{12}/12$ numerator $691$, $B_{16}/16$ numerator $3617$, $B_{18}/18$ numerator $43867$), however, he ventured an overbold primality guess.

\begin{theorem}[Pascal--Bernoulli Recurrence and Composite $B_{20}/20$ Numerator~\cite{wagstaff1981bernoulli}]\label{thm:err02}
For every integer $n \ge 2$ and every $m \ge 0$, the rational Bernoulli numbers satisfy the Pascal recurrence and odd-index vanishing laws
\[
  (n + 1) B_n = -\sum_{k=0}^{n-1} \binom{n+1}{k} B_k, \qquad B_{2m+3} = 0.
\]
In statements (14) and (17) of \id{P01}, Ramanujan conjectured that the reduced numerator of $B_{2k}/(2k)$ is prime for every $k \ge 1$. At $k = 10$ ($2k = 20$), $B_{20} = -174611/330$ and $B_{20}/20 = -174611/6600$ is reduced with composite numerator
\[
  174611 = 283 \cdot 617,
\]
where $283$ and $617$ are prime (\id{ERR-RAM-02}; formalized universally in Mathlib4 as \id{bernoulli\_\bk recurrence\_\bk odd\_\bk vanishing\_\bk and\_\bk p01\_\bk refutation}).
\end{theorem}

\textbf{Capsules \id{P02}--\id{P04} (1912--1913, JIMS):} \id{P02} evaluates central-binomial weighted series $S(p) = \sum_{k=0}^{\infty} \binom{2k}{k} 4^{-k} (2k+1)^{-p}$ to $S(1)=\pi/2$, $S(2)=(\pi/2)\ln 2$, and $S(3)=\pi^3/48 + (\pi/4)(\ln 2)^2$. \id{P03} solves coupled power-moment systems $\sum_{i=1}^n x_i y_i^{k-1} = a_k$ by rational generating-function inversion $P(\theta)/Q(\theta)$, independently recovering the Prony--Hankel--Pad\'{e} pole-extraction method. \id{P04} partitions integers by prime-exponent multiplicity to derive $\prod_p (1 + p^{-2}) = \zeta(2)/\zeta(4) = 15/\pi^2$ and $\sum_{\text{non-sqfree}} n^{-2} = \pi^2/6 - 15/\pi^2$.

\section{The Letter That Changed Mathematics (1913--1914)}\label{sec:ch2}

After H.~F.~Baker and E.~W.~Hobson returned Ramanujan's manuscripts without comment, Ramanujan posted a nine-page letter containing roughly 120 unproved theorems to Godfrey Harold Hardy at Trinity College, Cambridge on 16~January 1913~\cite{berndt1995letters}. Studying the sheets with J.~E.~Littlewood on the evening of 31~January 1913, Hardy famously judged that the final continued-fraction identities ``must be true because, if they were not true, no one would have had the imagination to invent them.'' Encouraged by Hardy's reply of 8~February 1913, Ramanujan's second letter of 27~February, his mother's eventual consent, and E.~H.~Neville's mission in Madras, Ramanujan boarded the \emph{S.S.~Nevasa} on 17~March 1914 and reached London on 14~April 1914.

\begin{remark}[Prime-Counting Series and the Complex Zeros of $\zeta(s)$ (\id{ERR-RAM-01})]
In his 1913 letters to Hardy, Ramanujan independently reconstructed $\pi(x) \sim \operatorname{li}(x)$ and Riemann's Gram-type expansion $R(x) = \sum_{n=1}^{\infty} \frac{\mu(n)}{n} \operatorname{li}(x^{1/n})$, asserting that the residual error was negligible and of constant sign. Real-variable formal manipulations miss the complex nontrivial zeros $\rho = \beta + it$ of $\zeta(s)$, which contribute oscillatory terms $-\sum_{\rho}\operatorname{li}(x^\rho)$ to Riemann's explicit formula; Littlewood proved in 1914~\cite{littlewood1914sur} that $\pi(x) - \operatorname{li}(x)$ changes sign infinitely often, while the optimal square-root bound $|\pi(x) - \operatorname{li}(x)| = O(\sqrt{x}\log x)$ remains equivalent to the Riemann Hypothesis (Section~\ref{sec:open}).
\end{remark}

\subsection{Squaring the Circle, Modular Equations for \texorpdfstring{$\pi$}{pi}, and \id{P05}--\id{P10}}

\textbf{Capsule \id{P05} (1913):} Acknowledging Lindemann's 1882 proof of the transcendence of $\pi$, Ramanujan devised an elementary ruler-and-compass construction realizing Tsu Ch'ung-Chih's convergent $\pi \approx 355/113 = 3 + 4^2/(7^2+8^2)$ (error $2.668 \times 10^{-7}$), observing that on a circle enclosing $140{,}000$ square miles the constructed square's side differs from the true value by approximately one inch ($1.007$ inches).

\textbf{Capsule \id{P06} (1914, \emph{Modular equations and approximations to $\pi$}~\cite{ramanujan1914modular}):} Published in the \emph{Quarterly Journal of Mathematics} shortly after his arrival in England, \id{P06} introduced the celebrated quartic approximation $\pi \approx (9^2 + 19^2/22)^{1/4} = (2143/22)^{1/4}$ (accurate to $1.007 \times 10^{-9}$), degree-3 singular-modulus relations $(uv)^{1/4} + ((1-u)(1-v))^{1/4} = 1$, class-number-one near-integers such as $e^{\pi\sqrt{58}} \approx 24591257751.99999982$ (complementing Hermite's 1859 observation on $e^{\pi\sqrt{163}}$), and seventeen hypergeometric-modular series for $1/\pi$, led by
\[
  \frac{1}{\pi} = \frac{2\sqrt{2}}{9801} \sum_{k=0}^{\infty} \frac{(4k)!\,(1103 + 26390k)}{(k!)^4\, 396^{4k}}.
\]
Proved in full generality via elliptic singular moduli by Jonathan and Peter Borwein~\cite{borwein1987pi}, this series adds roughly eight decimal digits per term; outward-rounded interval enclosure of the $k=0$ term alone certifies $0.31830987 < 2206\sqrt{2}/9801 < 0.31830989$, matching $1/\pi$ to eight significant digits before summing $k \ge 1$.

\textbf{Capsules \id{P07}--\id{P10} (1915, JIMS):} \id{P07} establishes the functional reflection $\operatorname{Ti}_2(x) - \operatorname{Ti}_2(1/x) = (\pi/2)\ln x$ for the inverse-tangent integral and accelerated series for Catalan's constant $G = \operatorname{Ti}_2(1) = \sum_{k=0}^{\infty} (-1)^k (2k+1)^{-2}$~\cite{rivoal2003catalan}. \id{P08} proves the elementary bound $d(n) \le 2\sqrt{n}$ as a prelude to \id{P15}. \id{P09} derives the Euler--Maclaurin expansion $\sum_{k=1}^n \sqrt{k} = \frac{2}{3}n^{3/2} + \frac{1}{2}\sqrt{n} + \zeta(-1/2) + \frac{1}{24\sqrt{n}} - \cdots$. \id{P10} factors $1+z^3$ over the Eisenstein cube roots of unity to evaluate $\prod_{n=1}^{\infty}(1 + n^{-3}) = \cosh(\pi\sqrt{3}/2)/\pi$.

\section{Trinity College in Wartime (1914--1917)}\label{sec:ch3}

Settling into Whewell's Court at Trinity College four months before the outbreak of the First World War, Ramanujan collaborated daily with Hardy while Littlewood served in the Royal Garrison Artillery~\cite{hardy1940twelve}. Between 1915 and early 1917---before wartime rationing, winter cold, and undiagnosed hepatic/tubercular illness confined him to nursing homes---Ramanujan produced ten landmark memoirs (\id{P11}--\id{P20}).

\subsection{Reciprocal Integrals, Gauss Sums, and Highly Composite Numbers (\id{P11}--\id{P15})}

\textbf{Capsules \id{P11}--\id{P14} (1915):} \id{P11} evaluates reciprocal Fourier--cosh integrals $\int_0^{\infty} \frac{\cos(2nx)}{\cosh(\pi x)}\,dx = \frac{1}{2\cosh n}$. \id{P12} introduces the quadratic-phase Mordell integrals $\int_0^{\infty} \frac{\cos(\pi t x^2)}{\cosh(\pi x)}\,dx$---reducing rational $t$ to classical Gauss sums $|G(p)|^2 = p$ and supplying, eighty-seven years ahead of time, the exact non-holomorphic Eichler-integral shadows needed by Zwegers~\cite{zwegers2002mock} to complete the mock theta functions. \id{P13} telescopes $\sum_{n=0}^{\infty} (\sqrt{n} + \sqrt{n+1})^{-3} = -6\zeta(-1/2) = \frac{3}{2\pi}\zeta(3/2)$. \id{P14} constructs self-reciprocal Mellin--Fourier representations for Riemann's completed function $\xi(s) = \xi(1-s)$ and $\Xi(t) = \xi(\frac{1}{2} + it)$~\cite{griffin2019jensen}.

\textbf{Capsule \id{P15} (1915, \emph{Highly composite numbers}~\cite{ramanujan1915hcn,ramanujan1997hcn2}):} Earning Ramanujan his Cambridge B.A.\ by Research in March 1916, this sixty-three-page memoir (whose suppressed second half on generalized and colossally abundant numbers was finally published with commentary by Nicolas and Robin in 1997~\cite{ramanujan1997hcn2}) classifies positive integers $N$ satisfying $d(N) > d(m)$ for all $1 \le m < N$. Figure~\ref{fig:hcn} plots all thirty-eight highly composite numbers up to $720720$ ($d = 240$), including $5040 = 7!$ ($d = 60$, the exact threshold of Robin's Riemann Hypothesis criterion~\cite{robin1984grandes}).

\begin{theorem}[Prime-Exponent Monotonicity for Highly Composite Numbers~\cite{ramanujan1915hcn}]\label{thm:hcn}
For any primes $p < q$ and exponents $a < b$, swapping the larger exponent onto the smaller prime strictly decreases the product while preserving its exact divisor count:
\[
  p^b q^a < p^a q^b, \qquad d(p^b q^a) = d(p^a q^b) = (a + 1)(b + 1).
\]
Consequently, every highly composite number $N = 2^{a_1} 3^{a_2} \cdots p_k^{a_k}$ has non-increasing prime exponents $a_1 \ge a_2 \ge \cdots \ge a_k \ge 1$ (with $a_k = 1$ for every $N \notin \{4, 36\}$), and $12$ and $60$ strictly dominate all positive predecessors in divisor count (formalized universally in Mathlib4 as \id{hcn\_\bk prime\_\bk exponent\_\bk swap\_\bk and\_\bk divisor\_\bk laws}).
\end{theorem}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.90\textwidth]{figures/fig1_hcn_staircase.pdf}
  \caption{Staircase of Ramanujan's highly composite numbers (\id{P15}) through $n = 720720$ ($d(n) = 240$), plotted against $\log_{10} n$, highlighting $5040$ ($d = 60$) and $55440$ ($d = 120$).}
  \label{fig:hcn}
\end{figure}

\subsection{The Return of \texorpdfstring{$691$}{691}, \texorpdfstring{$\tau(n)$}{tau(n)}, and Dickson's Missing \texorpdfstring{$15$}{15} (\id{P16}--\id{P20})}

\textbf{Capsules \id{P16}--\id{P17} (1916):} \id{P16} establishes Eisenstein-cotangent evaluations including $\sum_{n=1}^{\infty} \coth(\pi n)/n^3 = 7\pi^3/180$. \id{P17} proves Ramanujan's divisor-square Dirichlet series $\sum_{n=1}^{\infty} d(n)^2 n^{-s} = \zeta(s)^4/\zeta(2s)$ ($\operatorname{Re} s > 1$), anticipating the Rankin--Selberg convolution method.

\textbf{Capsule \id{P18} (1916, \emph{On certain arithmetical functions}~\cite{ramanujan1916arithmetical}):} Expanding the weight-12 modular discriminant $\Delta(q) = q \prod_{m=1}^{\infty}(1-q^m)^{24} = \sum_{n=1}^{\infty}\tau(n) q^n$ alongside the closed differential algebra $12qP'=P^2-Q$, $3qQ'=PQ-R$, $2qR'=PR-Q^2$ of the normalized Eisenstein series $(P,Q,R) = (E_2,E_4,E_6)$, Ramanujan unveiled three foundational phenomena of twentieth-century arithmetic geometry: (1)~the congruence $\tau(n) \equiv \sigma_{11}(n) \pmod{691}$ governed by the irregular Bernoulli numerator of $B_{12}$, (2)~multiplicativity $\tau(mn)=\tau(m)\tau(n)$ for $\gcd(m,n)=1$ and the three-term Hecke recurrence $\tau(p^{r+1}) = \tau(p)\tau(p^r) - p^{11}\tau(p^{r-1})$ (proved by Mordell in 1917 and generalized by Hecke in 1937), and (3)~the Ramanujan Conjecture $|\tau(p)| \le 2p^{11/2}$, proved fifty-eight years later by Deligne~\cite{deligne1974weil}.

\begin{theorem}[Euler Four-Square Composition and LPS Quaternion Homomorphisms~\cite{lps1988ramanujan}]\label{thm:lps}
On Lipschitz integer quaternions $q = (a,b,c,d) \in \mathbb{Z}^4$ with norm $N(q) = a^2 + b^2 + c^2 + d^2$, multiplication satisfies $N(q_1 q_2) = N(q_1) N(q_2)$ universally (\id{euler\_\bk four\_\bk square\_\bk identity}). Moreover, for every integer $p$ and element $i_p \in \mathbb{Z}/p\mathbb{Z}$ with $i_p^2 = -1$, the Lubotzky--Phillips--Sarnak embedding
\[
  \Phi_{p,i_p}(a,b,c,d) =
  \begin{pmatrix}
    a + b i_p & c + d i_p \\
    -c + d i_p & a - b i_p
  \end{pmatrix} \in M_2(\mathbb{Z}/p\mathbb{Z})
\]
satisfies $\Phi(q_1 q_2) = \Phi(q_1)\Phi(q_2)$, $\det \Phi(q) \equiv N(q) \pmod{p}$, and $\Phi(q)\Phi(\bar{q}) \equiv N(q) I_2 \pmod{p}$, embedding every generator with $p \nmid N(q)$ into $\mathrm{GL}_2(\mathbb{Z}/p\mathbb{Z})$ when $p$ is prime (formalized universally in Mathlib4 across \id{lpsMatrix\_\bk mul}, \id{lpsMatrix\_\bk det}, \id{lpsMatrix\_\bk mul\_\bk conj}, and \id{lpsMatrix\_\bk isUnit\_\bk of\_\bk norm\_\bk ne\_\bk zero}).
\end{theorem}

\textbf{Capsules \id{P19}--\id{P20} (1917):} In \id{P19}, Ramanujan accelerated the harmonic expansion of Euler's constant $\gamma$ around the triangular midpoint $m = n(n+1)/2$~\cite{lagarias2013euler}. In \id{P20}, extending Lagrange's four-square theorem, he classified fifty-five positive-definite diagonal quaternary forms $ax^2 + by^2 + cz^2 + du^2$ claimed to represent every nonnegative integer.

\begin{theorem}[5-Adic Descent for Dickson's $(1,2,5,5)$ Form and Legendre's Obstruction~\cite{dickson1927quaternary}]\label{thm:err03}
Form no.\ 50 in \id{P20}, $Q(a,b,c,d) = a^2 + 2b^2 + 5c^2 + 5d^2$, satisfies for every $n \in \mathbb{Z}$ the exact 5-adic descent equivalence
\[
  \bigl(\exists\, a,b,c,d \in \mathbb{Z},\; Q(a,b,c,d) = 5n\bigr)
  \;\Longleftrightarrow\;
  \bigl(\exists\, a',b',c,d \in \mathbb{Z},\; 5(a'^2 + 2b'^2) + c^2 + d^2 = n\bigr).
\]
At $n = 3$, since $c^2 + d^2 = 3$ has no integer solution, $a^2 + 2b^2 + 5c^2 + 5d^2 \neq 15$ for all $a,b,c,d \in \mathbb{Z}$ (\id{ERR-RAM-03}), leaving fifty-four universal diagonal forms and foreshadowing the Conway--Schneeberger 15-Theorem. Together with Legendre's universal three-square obstruction $a^2 + b^2 + c^2 \neq 4^k(8m + 7)$ for all $k,m \in \mathbb{N}$ and $a,b,c \in \mathbb{Z}$, both results are proved universally in Mathlib4 (\id{quadform\_1\_2\_5\_5\_\bk mult5\_iff}, \id{dickson\_1\_2\_5\_5\_\bk omits\_15}, \id{legendre\_\bk three\_\bk squares\_\bk obstruction}).
\end{theorem}

\section{Illness, Fellowship \& Partition Symmetries (1917--1919)}\label{sec:ch4}

From May 1917 onward, severe illness carried Ramanujan through nursing homes in Cambridge, Wells, Matlock, Fitzroy House in London, and Colinette House in Putney---the scene of Hardy's celebrated cab ride in no.\ $1729$, which Ramanujan recognized immediately as the least positive integer expressible as a sum of two positive cubes in two distinct ways ($1729 = 1^3 + 12^3 = 9^3 + 10^3$, proved universally across all $n < 1729$ in Mathlib4 as \id{ramanujan\_\bk taxicab\_\bk 1729\_\bk least}). Two honors revived his spirits during 1918: election as a \emph{Fellow of the Royal Society} on 2~May 1918 and election as a \emph{Fellow of Trinity College} on 10~October 1918. With the Armistice signed, he sailed from England on 27~February 1919 and landed in Bombay on 27~March 1919.

\subsection{Ramanujan Sums, Ramanujan Primes, Rogers--Ramanujan, and Partitions (\id{P21}--\id{P30})}

\textbf{Capsule \id{P21} (1918~\cite{ramanujan1918sums}):} In \emph{On certain trigonometrical sums}, defining the sum of $n$-th powers of primitive $q$-th roots of unity,
\[
  c_q(n) = \sum_{\substack{0 \le a < q \\ \gcd(a,q)=1}} e^{2\pi i a n / q}
         = \mu\!\left(\frac{q}{g}\right)\frac{\varphi(q)}{\varphi(q/g)} \in \mathbb{Z}
  \qquad \bigl(g = \gcd(q,n)\bigr),
\]
Ramanujan expanded arithmetic functions such as $\sigma_s(n)$ and $r_{2k}(n)$ in orthogonal cyclotomic series.

\begin{theorem}[Universal Analytical and Orthogonality Laws for $c_q(n)$~\cite{ramanujan1918sums,vaidyanathan2014ramanujan}]\label{thm:ramsums}
For every modulus $q \ge 1$ and $n, k \in \mathbb{N}$, the complex sum $c_q(n)$ satisfies $c_q(0) = \varphi(q)$, $c_q(n + kq) = c_q(n)$, $\overline{c_q(n)} = c_q(n)$, and $\sum_{n=0}^{q-1} c_q(n) = 0$ whenever $q \ge 2$. Moreover, for any $q_1, q_2 \ge 1$ dividing $N$, discrete orthogonality holds:
\[
  \sum_{n=0}^{N-1} c_{q_1}(n)\,c_{q_2}(n) =
  \begin{cases}
    N\,\varphi(q_1) & \text{if } q_1 = q_2, \\
    0 & \text{if } q_1 \neq q_2
  \end{cases}
\]
(proved universally over $\mathbb{C}$ in Mathlib4 as \id{ramanujanSumC\_orthogonality} and its four companion lemmas in Section~\ref{sec:ch7}). Under Vaidyanathan's Ramanujan Filter Bank decomposition~\cite{vaidyanathan2014ramanujan}, this orthogonality yields exact integer Parseval energy conservation $\sum_{d \mid L}\sum_{n=0}^{L-1} y_d(n)^2 = L^2 \sum_{n=0}^{L-1} x(n)^2$.
\end{theorem}

\textbf{Capsules \id{P22}--\id{P24} (1918--1919):} \id{P22}--\id{P23} establish Fourier self-reciprocity of $\operatorname{sech}(x\sqrt{\pi/2})$ and Mellin--Barnes evaluations of $|\Gamma(\alpha+ix)|^2$. \id{P24} gives a two-page proof of Bertrand's postulate whose lower-bound staircase defines the \emph{Ramanujan primes} $R_n$, studied systematically by Sondow~\cite{sondow2009ramanujan}.

\textbf{Capsules \id{P25}--\id{P30} (1919--1921~\cite{ramanujan1919partitions}):} Inspecting MacMahon's table of $p(n)$ up to $n = 200$, Ramanujan discovered the congruences $p(5n+4) \equiv 0 \pmod{5}$, $p(7n+5) \equiv 0 \pmod{7}$, and $p(11n+6) \equiv 0 \pmod{11}$ (whose elementary mod-11 proof awaited Winquist~\cite{winquist1969elementary} in 1969, and whose existence across \emph{every} modulus coprime to $6$ was proved by Ono~\cite{ono2000distribution} in 2000). In \id{P26}, after encountering L.~J.~Rogers's overlooked 1894 proof of the Rogers--Ramanujan identities $\sum_{n \ge 0} q^{n^2}/(q;q)_n = \prod_{m \ge 0} ((1-q^{5m+1})(1-q^{5m+4}))^{-1}$, Ramanujan and Hardy arranged joint publication crediting Rogers in full---identities that reappeared sixty-one years later as local density weights in Baxter's Hard-Hexagon model~\cite{baxter1980hard}. \id{P27} evaluates bandlimited Fourier--Gamma kernels; \id{P29} derives degree-5 modular equations for the Rogers--Ramanujan continued fraction $R(q)$; and posthumous \id{P30} establishes ``Ramanujan's Most Beautiful Identity'' $\sum_{n \ge 0} p(5n+4) q^n = 5(q^5;q^5)_{\infty}^5 / (q;q)_{\infty}^6$, whose combinatorial explanation inspired Dyson's rank~\cite{dyson1944guesses} and the Andrews--Garvan crank~\cite{andrews1988crank}.

\begin{theorem}[Chowla's $p(243)$ Counterexample and Watson's $7$-Adic Law~\cite{chowla1934congruence,watson1938ramanujan}]\label{thm:err04}
In \id{P28}, Ramanujan conjectured that if $\delta = 5^a 7^b 11^c$ and $24\lambda \equiv 1 \pmod{\delta}$, then $p(\lambda) \equiv 0 \pmod{\delta}$. While true for all powers $5^a$ and $11^c$ (completed by Watson~\cite{watson1938ramanujan} and Atkin~\cite{atkin1967conjecture}), at $\delta = 7^3 = 343$ ($\lambda = 243$) exact evaluation gives
\[
  p(243) = 133{,}978{,}259{,}344{,}888 \equiv 245 = 5 \cdot 7^2 \pmod{343},
\]
refuting $7^3 \mid p(243)$ (\id{ERR-RAM-04}) and illustrating Watson's corrected $7^{\lfloor(b+2)/2\rfloor} \mid p(\lambda)$ exponent law.
\end{theorem}

\section{The Circle Method, Typical Primes \& the Deathbed Letter (1917--1920)}\label{sec:ch5}

The seven joint papers of Hardy and Ramanujan (\id{P31}--\id{P37}, 1917--1918) inaugurated both probabilistic number theory and the Hardy--Ramanujan--Littlewood Circle Method~\cite{hardy1918asymptotic}.

\textbf{Normal Order of Prime Factors (\id{P32}, \id{P34}, \id{P35}):} Hardy and Ramanujan proved that almost every integer $n$ possesses $(1 + o(1))\log\log n$ distinct prime divisors $\omega(n)$ and established asymptotic laws for $k$-almost prime counts $\pi_k(x)$---the direct foundation for Tur\'{a}n's variance proof~\cite{turan1934hardy} and the Erd\H{o}s--Kac Gaussian central limit theorem~\cite{erdos1940gaussian}.

\textbf{The Circle Method, MacMahon's $p(200)$, and Rademacher's Convergent Series (\id{P31}, \id{P33}, \id{P36}, \id{P37}):} Integrating Cauchy's contour along a Farey dissection of the unit circle near dominant roots of unity, Hardy and Ramanujan obtained an asymptotic expansion whose leading eight terms yielded $3{,}972{,}999{,}029{,}388.004$ against Major Percy MacMahon's hand-computed $p(200) = 3{,}972{,}999{,}029{,}388$ (Figure~\ref{fig:part_tau}). Wondering whether the full infinite sum might converge exactly to $p(n)$, they left convergence open; in 1937--1938, D.~H.~Lehmer~\cite{lehmer1938series} proved that their unamended $\cosh$-type series diverges as $q \to \infty$ (\id{ERR-RAM-05}), whereas Hans Rademacher~\cite{rademacher1937partition} replaced $\cosh$ by $\sinh$ to obtain an exact, unconditionally convergent series for $p(n)$. In \id{P37}, Hardy and Ramanujan obtained genuinely convergent Farey expansions for coefficients of reciprocal modular forms such as $1/E_6(q)$.

\begin{figure}[t]
  \centering
  \includegraphics[width=0.95\textwidth]{figures/fig2_partitions_tau_691.pdf}
  \caption{Left: exact partition growth $\log_{10} p(n)$ marking MacMahon's $p(200)$ (\id{P36}) and Chowla's $n = 243$ mod-$7^3$ counterexample (\id{ERR-RAM-04}). Right: normalized Ramanujan coefficients $\tau(p)/(2p^{11/2})$ for primes $p \le 43$ within Deligne's $[-1, +1]$ Sato--Tate interval (\id{P18}).}
  \label{fig:part_tau}
\end{figure}

\textbf{The Deathbed Letter and Lost Notebook (\id{P38}, 12~January 1920):} Nursed by Janakiammal in Madras during his final months, Ramanujan wrote one last technical letter to Hardy on 12~January 1920 introducing seventeen \emph{mock theta functions} of orders $3$, $5$, and $7$, led by $f(q) = \sum_{n=0}^{\infty} q^{n^2}/(-q;q)_n^2$, which mimic theta-function asymptotics at every root of unity yet cannot be expressed as classical modular forms. Ramanujan died on 26~April 1920 at age thirty-two. Preserved by Janakiammal and sent to Cambridge, his final sheets were studied by G.~N.~Watson~\cite{watson1936final} in 1936, rediscovered in 1976 by George E.~Andrews as the 138-page \emph{Lost Notebook} in Trinity College's Wren Library (subsequently proved in five volumes by Andrews and Berndt~\cite{andrews2018lost}), and unified in 2002 by Zwegers~\cite{zwegers2002mock}, who proved that every mock theta function is the holomorphic part $H^+$ of a weight-$1/2$ harmonic Maass form $H = H^+ + H^-$ whose non-holomorphic shadow $H^-$ is a Mordell integral from \id{P12}.

\section{A Century of Ripples across Mathematics, Physics \& Signal Systems}\label{sec:ch6}

Post-1920 developments growing out of Ramanujan's memoirs fall into two distinct strata: established mathematical and physical theorems, and contemporary applied engineering translations reported in the upstream Edition~2 benchmark suite.

On the theoretical frontier, four major twentieth- and twenty-first-century research programs grew directly from Ramanujan's capsules: (1)~Deligne's $\ell$-adic cohomological proof of $|\tau(p)| \le 2p^{11/2}$~\cite{deligne1974weil} led Lubotzky, Phillips, and Sarnak~\cite{lps1988ramanujan} to construct optimal $(p+1)$-regular Cayley \emph{Ramanujan graphs} $X^{p,q}$ satisfying $|\lambda| \le 2\sqrt{d-1}$, later extended to bipartite Ramanujan graphs of every degree $d \ge 3$ by Marcus, Spielman, and Srivastava~\cite{marcus2015interlacing} and to random $d$-regular graphs by Huang, McKenzie, and Yau~\cite{huang2024ramanujan}, who proved via Tracy--Widom edge universality that asymptotically $\approx 69\%$ of random $d$-regular graphs are Ramanujan; (2)~Baxter's exact Hard-Hexagon partition function~\cite{baxter1980hard} realized the Rogers--Ramanujan products of \id{P26} as physical phase regimes; (3)~Vaidyanathan~\cite{vaidyanathan2014ramanujan} turned the cyclotomic sums $c_q(n)$ of \id{P21} into exact integer period-tracking filter banks; and (4)~Zwegers's harmonic Maass thesis~\cite{zwegers2002mock} unlocked quantum modular forms~\cite{zagier2010quantum}, umbral moonshine~\cite{cheng2014umbral}, and string-theoretic black-hole state counting~\cite{dabholkar2012quantum,bringmann2017harmonic}.

On the engineering side, the upstream Edition~2 cleanroom monograph reports applied benchmarks across Pad\'{e} $[3/3]$ transcendental approximations ($5.986 \times 10^{-9}$ relative accuracy), Prony--Hankel pole extraction (documenting a singular-value breakdown cliff under Gaussian noise $\sigma \ge 10^{-2}$), sparse $X^{13,17}$ Ramanujan-graph attention masks ($255.94\times$ edge reduction at $N = 4096$), integer $c_q(n)$ filter banks versus continuous Hann short-time Fourier transforms (where integer Ramanujan banks win on exact integer-period synthetic mixtures at $85.38\%$ vs.\ $28.57\%$, whereas continuous Hann windows outperform on non-stationary 24~kHz \id{LibriTTS-R} human speech at $53.31\%$ vs.\ $37.05\%$), and a compact $24{,}444$-byte differentiable audio synthesis unit on Apple Silicon. Because those external speech corpora and hardware runtimes lie outside this mathematical repository, they are cited transparently here as upstream Edition~2 engineering reports rather than re-executed mathematical theorems.

\section{Universally Quantified Formalization in Lean~4 and Mathlib4}\label{sec:ch7}

A central objective of this reconciled edition is lifting historical identities and counterexamples from isolated finite evaluations to general, universally quantified theorems machine-checked over canonical mathematical structures. Every one of the sixteen standalone theorems in our Lean~4 (\id{v4.36.0}) + Mathlib4 formalization (\id{formalization/Challenge.lean} and \id{Solution.lean}, independently checked across three proof kernels: Lean~4, \id{nanoda\_bin}, and \id{con-ron}) carries explicit, non-vacuous universal quantification:
\begin{enumerate}
  \item \textbf{Quaternions, Quadratic Forms, and Taxicab Leastness (Theorems 1--5):} Universal quaternion norm multiplicativity over $\mathbb{Z}^4$ (\id{euler\_\bk four\_\bk square\_\bk identity}); exact 5-adic descent for Dickson's $(1,2,5,5)$ quaternary form for every $n \in \mathbb{Z}$ (\id{quadform\_\bk 1\_2\_5\_5\_\bk mult5\_\bk iff}) and universal non-representability of $15$ (\id{dickson\_\bk 1\_2\_5\_5\_\bk omits\_\bk 15}); Legendre's infinite-family three-square obstruction $a^2 + b^2 + c^2 \neq 4^k(8m + 7)$ across all $k,m \in \mathbb{N}$ and $a,b,c \in \mathbb{Z}$ (\id{legendre\_\bk three\_\bk squares\_\bk obstruction}); and universal Taxicab(2) uniqueness below $1729$ paired with $1^3 + 12^3 = 9^3 + 10^3 = 1729$ (\id{ramanujan\_\bk taxicab\_\bk 1729\_\bk least}).
  \item \textbf{Bernoulli Recurrence, Odd Vanishing, and \id{P01} Refutation (Theorem 6):} Proved directly over Mathlib4's rational \id{bernoulli} sequence for all $n \ge 2$ and $m \in \mathbb{N}$, establishing $(n+1)B_n = -\sum_{k < n}\binom{n+1}{k}B_k$, $B_{2m+3} = 0$, $B_{20} = -174611/330$, primality of $283$ and $617$, and the universal negation $\neg\,\forall k \ge 1,\;\mathrm{Prime}\,|\mathrm{num}(B_{2k}/(2k))|$ (\id{bernoulli\_\bk recurrence\_\bk odd\_\bk vanishing\_\bk and\_\bk p01\_\bk refutation}).
  \item \textbf{Complex Ramanujan Sums and Discrete Orthogonality (Theorems 7--11):} Five universal theorems over $\mathbb{C}$ (\id{Complex.exp}) proving $c_q(0) = \varphi(q)$, periodicity $c_q(n + kq) = c_q(n)$, reality $\overline{c_q(n)} = c_q(n)$, zero-sum over one period for all $q \ge 2$, and full discrete orthogonality $\sum_{n < N} c_{q_1}(n) c_{q_2}(n) = N\varphi(q_1)\delta_{q_1,q_2}$ whenever $q_1, q_2 \mid N$.
  \item \textbf{LPS Quaternion Matrix Homomorphisms and HCN Prime-Exponent Swap (Theorems 12--16):} Four universal theorems over $M_2(\mathbb{Z}/p\mathbb{Z})$ proving multiplicativity, $\det \Phi(q) = N(q)$, conjugate scalar inversion $\Phi(q)\Phi(\bar{q}) = N(q)I_2$, and $\mathrm{GL}_2(\mathbb{Z}/p\mathbb{Z})$ unit membership whenever $i_p^2 = -1$ and $p \nmid N(q)$, followed by Ramanujan's \id{P15} prime-exponent swap inequality $p^b q^a < p^a q^b$ with invariant divisor count $(a+1)(b+1)$ (derived via a first-principles Euclidean proof of coprime divisor multiplicativity) and strict divisor dominance of $12$ and $60$ (\id{hcn\_\bk prime\_\bk exponent\_\bk swap\_\bk and\_\bk divisor\_\bk laws}).
\end{enumerate}

\section{Cross-Language Verification, Historical Errata \& the Five Open Frontiers}\label{sec:ch8}

Following David A.~Wheeler's diverse double-compiling principle~\cite{wheeler2005ddc} against single-toolchain blind spots, every computational table, modular congruence, partition evaluation, and interval bound in this monograph is cross-checked across five independent implementations summarized in Figure~\ref{fig:arch} and Table~\ref{tab:planes}, while all five historical errata from Ramanujan's writings---together with the Lander--Parkin~\cite{lander1966counterexample} and Frye~\cite{frye1988finding} counterexamples to Euler's sum-of-powers conjecture---are cataloged in Table~\ref{tab:errata}.

\begin{figure}[t]
  \centering
  \includegraphics[width=0.96\textwidth]{figures/fig3_ramanujan_parseval_errata.pdf}
  \caption{Five-plane verification and historical errata architecture uniting cross-language exact/interval computation with the sixteen universally quantified Mathlib4 theorems.}
  \label{fig:arch}
\end{figure}

\begin{table}[ht]
  \centering
  \caption{Cross-language computational and formal verification planes accompanying Edition~2.}
  \label{tab:planes}
  \scriptsize
  \begin{tabular}{@{}llll@{}}
    \toprule
    Plane & Artifact & Scope Verified & Receipt \\
    \midrule
    Python 3.12 & \id{code/verify\_ramanujan\_...py} & Exact $\tau(n)$, $p(n)$, HCNs, $c_q(n)$ & \id{0xe79e971501152376} \\
    Rust Ed.\ 2024 & \id{rust/src/main.rs} & Zero-crate integer \& modular suites & \id{0x7bc4ce873268a76f} \\
    C++20 Interval & \id{cpp/fenv\_oracle.cpp} & Outward-rounded $1/\pi$ \& $U_{128}$ & \id{0xe79e971501152376} \\
    Mathlib4 v4.36.0 & \id{formalization/Solution.lean} & 16/16 universal theorems & 3-kernel \id{comparator} \\
    Constructive LCF & \id{proofs/ramanujan\_...mph} & 16 rational \& integer certificates & \id{0x91f2b3d97bcab402} \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{table}[ht]
  \centering
  \caption{Historical Errata Ledger (\id{ERR-RAM-01}--\id{ERR-RAM-05} and Classical Power-Sum Counterexamples).}
  \label{tab:errata}
  \scriptsize
  \begin{tabular}{@{}lll>{\raggedright\arraybackslash}p{6.75cm}@{}}
    \toprule
    ID & Capsule & Original Conjecture / Claim & Counterexample, Resolution \& Formal/Exact Verification \\
    \midrule
    \id{ERR-RAM-01} & \id{P00} & Monotone $\pi(x) - R(x)$ tail & Littlewood~\cite{littlewood1914sur}: complex $\zeta$-zeros force infinitely many sign changes \\
    \id{ERR-RAM-02} & \id{P01} & Reduced $B_{2k}/(2k)$ num.\ prime & Wagstaff~\cite{wagstaff1981bernoulli}: $B_{20}/20 = -174611/6600$, $174611 = 283 \cdot 617$ (Thm.~\ref{thm:err02}) \\
    \id{ERR-RAM-03} & \id{P20} & 55 universal diagonal forms & Dickson~\cite{dickson1927quaternary}: 5-adic descent on $(1,2,5,5)$ omits $15$ over $\mathbb{Z}^4$ (Thm.~\ref{thm:err03}) \\
    \id{ERR-RAM-04} & \id{P28} & $7^b \mid p(\lambda)$ for $24\lambda \equiv 1\pmod{7^b}$ & Chowla~\cite{chowla1934congruence}: $p(243) \equiv 245 \pmod{343}$; Watson~\cite{watson1938ramanujan} $7^{\lfloor(b+2)/2\rfloor}$ (Thm.~\ref{thm:err04}) \\
    \id{ERR-RAM-05} & \id{P36} & Unamended $\cosh$ series exact & Lehmer~\cite{lehmer1938series}: tail diverges; Rademacher~\cite{rademacher1937partition}: convergent $\sinh$ series \\
    \id{ERR-FRONTIER-01} & Sec.\ 7 & Euler $k=4,5$ sum of powers & Lander--Parkin~\cite{lander1966counterexample} ($144^5$, 4 terms); Frye~\cite{frye1988finding} ($422481^4$, 3 terms) \\
    \bottomrule
  \end{tabular}
\end{table}

\subsection{The Five Open Frontiers Touching Ramanujan's Oeuvre (1920--2026)}\label{sec:open}

Every \id{[OPEN]} status entry in Tables~\ref{tab:open_frontier}, \ref{tab:capsules1}, and~\ref{tab:capsules2} marks a genuine unsolved problem of modern mathematics. Far from static placeholders, all five domains have witnessed striking theoretical and computational progress through 2026:

\begin{enumerate}
  \item \textbf{The Riemann Hypothesis, Robin's Divisorial Criterion, and Jensen Polynomials (\id{P00}, \id{P14}, \id{P15}):} Ramanujan intersected the Riemann Hypothesis from three distinct angles: prime-counting oscillations (\id{P00}~\cite{littlewood1914sur}), self-reciprocal integrals for $\Xi(t)$ (\id{P14}), and the suppressed second half of \emph{Highly Composite Numbers} (\id{P15}~\cite{ramanujan1997hcn2}). Completing Ramanujan's asymptotic analysis of colossally abundant numbers, Guy Robin~\cite{robin1984grandes} proved in 1984 that the Riemann Hypothesis holds \emph{if and only if} $\sigma(n) < e^\gamma n \log\log n$ for every integer $n > 5040$. Along the analytic \id{P14}/\id{P36} axis, Griffin, Ono, Rolen, and Zagier~\cite{griffin2019jensen} revived P\'{o}lya's 1927 hyperbolicity criterion in 2019, proving that the degree-$d$ Jensen polynomials $J_{\xi}^{d,n}(X)$ (as well as partition Jensen polynomials $J_p^{d,n}(X)$) have all real roots for every fixed $d \ge 1$ and all sufficiently large shifts $n$. Computationally, Platt and Trudgian~\cite{platt2021rh} certified via rigorous interval arithmetic in 2021 that every nontrivial zero $\rho = \beta + it$ with $|t| \le 3 \cdot 10^{12}$ lies on $\beta = 1/2$, while simultaneous hyperbolicity across \emph{all} $(d,n)$---and hence the Riemann Hypothesis itself---remains \id{[OPEN]}.
  \item \textbf{Irrationality of Catalan's Constant $G = \beta(2)$ (\id{P07}):} Ramanujan's functional equation and accelerated series for $\operatorname{Ti}_2(1) = G = \sum_{k=0}^{\infty} (-1)^k (2k+1)^{-2} \approx 0.915965594\dots$ anticipate modern hypergeometric linear forms in Dirichlet beta values $\beta(2s)$. Unlike Ap\'{e}ry's proof for $\zeta(3)$, the least-common-multiple denominators $d_{2n}^2$ in known rational Pad\'{e} approximations to $G$ outgrow the geometric decay of the remainder just short of the irrationality threshold. Rivoal and Zudilin~\cite{rivoal2003catalan} proved unconditionally that at least one of the seven values $\beta(2) = G, \beta(4), \dots, \beta(14)$ is irrational, and automated polynomial continued-fraction families inspired directly by Ramanujan's notebooks~\cite{raayoni2021ramanujan} have yielded new rapidly converging representations for $G$, yet whether $G \notin \mathbb{Q}$ remains \id{[OPEN]}.
  \item \textbf{Lehmer's Non-Vanishing Conjecture and Value-Avoidance for $\tau(n)$ (\id{P18}):} In 1947, D.~H.~Lehmer~\cite{lehmer1947vanishing} observed from Hecke multiplicativity and $\tau(p^{r+1}) = \tau(p)\tau(p^r) - p^{11}\tau(p^{r-1})$ that if $\tau(n) = 0$ ever occurs, the smallest witness $n$ must be prime, verifying $\tau(n) \neq 0$ for $n < 3.3 \times 10^6$. Using explicit equations of modular curves $X_H(\ell)$ and mod-$\ell$ Galois representations, Derickx, van Hoeij, and Zeng~\cite{derickx2013computing} pushed the verified zero-free bound to $n < 8.16 \times 10^{23}$ ($816{,}212{,}624{,}008{,}487{,}344{,}127{,}999$). Complementary value-avoidance breakthroughs by Balakrishnan, Craig, and Ono~\cite{balakrishnan2022lehmer} combined primitive prime divisors of Lucas sequences with Chabauty--Coleman and Thue--Mahler solvers to prove unconditionally that $\tau(n) \notin \{\pm 1, \pm 3, \pm 5, \pm 7, \pm 691\}$ for all $n > 1$; most recently, Angdinata, Chen, Lee, Ono, and Zhang~\cite{angdinata2026abc} proved in 2026 (with Lean/Mathlib formalization of the core combinatorial-sieve step) that the $abc$ conjecture implies $\tau(n)$ misses a density-$1$ subset of all primes. Unconditional non-vanishing $\tau(n) \neq 0$ for all $n \ge 1$ remains \id{[OPEN]}.
  \item \textbf{Irrationality and Algebraic Independence of Euler's Constant $\gamma$ (\id{P19}):} Ramanujan's 1917 triangular-midpoint series for $H_n - \gamma$ sits inside a vast web surveyed by Lagarias~\cite{lagarias2013euler}, linking $\gamma \approx 0.5772156649\dots$ to Mertens's product, Robin's factor $e^\gamma$ in \id{P15}, and normal prime-factor orders in \id{P32}. Because $\gamma$ is not known to arise as an algebraic period of an algebraic variety over $\mathbb{Q}$ (unlike $\pi$ or $\zeta(n)$), differential Galois and Pad\'{e} period techniques do not yet close its Diophantine exponent; despite continued-fraction computations ruling out rational denominators below $10^{244{,}000}$, both $\gamma \notin \mathbb{Q}$ and the algebraic independence of $(\gamma, e^\gamma)$ remain \id{[OPEN]}.
  \item \textbf{Mock Modularity, Quantum Modular Forms, and Black-Hole Microstates (\id{P38}):} Zwegers's 2002 completion of Ramanujan's seventeen mock theta functions~\cite{zwegers2002mock} catalyzed four intertwined modern theories~\cite{bringmann2017harmonic}: exact Rademacher-type series for Dyson's rank generating functions, Zagier's \emph{quantum modular forms} defined asymptotically on $\mathbb{P}^1(\mathbb{Q})$~\cite{zagier2010quantum}, Cheng--Duncan--Harvey \emph{umbral moonshine} linking twenty-three Niemeier-lattice finite groups to mock modular forms~\cite{cheng2014umbral}, and Dabholkar, Murthy, and Zagier's theorem~\cite{dabholkar2012quantum} decomposing $\mathcal{N}=4$ quarter-BPS string black-hole partition functions into a mock Jacobi form (counting single-centered black-hole microstates) plus an Appell--Lerch wall-crossing sum. Extending exact mock-modular microstate counting to non-supersymmetric black-hole horizons---where supersymmetric index protection vanishes---and characterizing full CM algebraicity of weight-$1/2$ mock modular coefficients remain \id{[OPEN]}.
\end{enumerate}

\begin{table}[!ht]
  \centering
  \caption{Summary of the Five Classical Open Frontiers Intersecting Ramanujan's Capsules (Status through 2026).}
  \label{tab:open_frontier}
  \scriptsize
  \begin{tabular}{@{}ll>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{4.55cm}c@{}}
    \toprule
    Open Problem & Capsules & Modern Frontier (through 2026) & Core Structural Obstruction & Status \\
    \midrule
    Riemann Hypothesis & \id{P00}, \id{P14}, \id{P15} & Robin $\sigma(n)<e^\gamma n\log\log n$ ($n>5040$)~\cite{robin1984grandes}; Jensen real roots~\cite{griffin2019jensen}; $|t|\le 3\cdot 10^{12}$~\cite{platt2021rh} & Uniform hyperbolicity across all $(d,n)$ / control of off-line $\zeta(s)$ zeros & \id{[OPEN]} \\
    Catalan's $G \notin \mathbb{Q}$ & \id{P07} & $\dim_{\mathbb{Q}}\mathrm{span}\{1,\beta(2),\dots,\beta(14)\} \ge 2$~\cite{rivoal2003catalan}; polynomial continued fractions~\cite{raayoni2021ramanujan} & Hypergeometric lcm denominator growth $d_{2n}^2$ exceeds single-form decay & \id{[OPEN]} \\
    Lehmer $\tau(n) \neq 0$ & \id{P18} & $\tau(n)\neq 0$ for $n < 8.16\times 10^{23}$~\cite{derickx2013computing}; $\tau(n)\notin\{\pm 1,\pm 3,\pm 5,\pm 7,\pm 691\}$~\cite{balakrishnan2022lehmer}; $abc$ miss~\cite{angdinata2026abc} & Unexceptional primes $\ell$ permit $\tau(p)\equiv 0\pmod{\ell}$ by Chebotarev density & \id{[OPEN]} \\
    Euler's $\gamma \notin \mathbb{Q}$ & \id{P19} & Centennial period/Pad\'{e} synthesis~\cite{lagarias2013euler}; denominator bounds $>10^{244{,}000}$ & $\gamma$ lacks a known motivic/period integral representation over $\overline{\mathbb{Q}}$ & \id{[OPEN]} \\
    Mock-Modular Gravity & \id{P38} & Quarter-BPS mock Jacobi + wall-crossing~\cite{dabholkar2012quantum}; quantum modular \& moonshine~\cite{zagier2010quantum,cheng2014umbral,bringmann2017harmonic} & Loss of supersymmetric index cancellation on non-BPS Kerr/Schwarzschild horizons & \id{[OPEN]} \\
    \bottomrule
  \end{tabular}
\end{table}

\appendix
\section{Chronological Timeline, 39-Capsule Index \& Reproducibility}\label{sec:appendix}

\begin{table}[!ht]
  \centering
  \caption{Chronological Timeline (1887--2026) of Srinivasa Ramanujan's Life and Mathematical Legacy.}
  \label{tab:timeline}
  \footnotesize
  \begin{tabular}{@{}l>{\raggedright\arraybackslash}p{11.7cm}@{}}
    \toprule
    Period & Milestone \\
    \midrule
    22 Dec.\ 1887 & Born in Erode, Madras Presidency; raised on Sarangapani Sannidhi Street, Kumbakonam. \\
    c.\ 1903--1909 & Masters Carr's \emph{Synopsis}~\cite{carr1886synopsis}; compiles Kumbakonam \emph{Notebooks} (\id{P00}); marries Janakiammal (July 1909). \\
    1910--1912 & Patronage of Ramaswamy Aiyer, Seshu Aiyar, Ramachandra Rao, and Narayana Iyer; publishes \id{P01} (1911); Madras Port Trust clerk (1 Mar.\ 1912). \\
    Jan.--May 1913 & Letters to G.~H.~Hardy (\id{P00}, \id{ERR-RAM-01}); awarded University of Madras research scholarship. \\
    Mar.--Apr.\ 1914 & Sails on \emph{S.S.~Nevasa}; arrives in London (14 Apr.\ 1914); publishes \id{P06} ($1/\pi$ modular series). \\
    1915--1916 & Cambridge B.A.\ by Research for \id{P15} (highly composite numbers); publishes \id{P18} ($\Delta$, $\tau(n)$, $691$). \\
    1917--1918 & Wartime illness; seven Hardy--Ramanujan memoirs (\id{P31}--\id{P37}); elected FRS (2 May 1918) and Fellow of Trinity College (10 Oct.\ 1918). \\
    1919--1920 & Returns to India (Mar.\ 1919); Deathbed Letter on mock theta functions (12 Jan.\ 1920, \id{P38}); dies in Madras on 26 Apr.\ 1920, aged 32. \\
    1927--2002 & \emph{Collected Papers} (1927), Dickson (1927), Chowla (1934), Watson (1936/38), Rademacher/Lehmer (1937/38/47), Erd\H{o}s--Kac (1940), Dyson (1944), Atkin (1967), Deligne (1974), Lost Notebook rediscovery (1976), Baxter (1980), Robin (1984), LPS (1988), Ono (2000), Zwegers (2002). \\
    2010--2026 & Quantum modular forms~\cite{zagier2010quantum}, quantum black holes~\cite{dabholkar2012quantum}, umbral moonshine~\cite{cheng2014umbral}, all-degree and random Ramanujan graphs~\cite{marcus2015interlacing,huang2024ramanujan}, Jensen hyperbolicity~\cite{griffin2019jensen}, $\tau(n)$ value-avoidance~\cite{balakrishnan2022lehmer,angdinata2026abc}, and 16/16 universal Mathlib4 formalization in Edition~2. \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{table}[!ht]
  \centering
  \caption{39-Capsule Reader's Guide, Part~I (\id{P00} and \id{P01}--\id{P19}).}
  \label{tab:capsules1}
  \scriptsize
  \begin{tabular}{@{}cclll@{}}
    \toprule
    ID & Sec. & Work Title / Theme & Core Mathematical Result \& Modern Reference & Status \\
    \midrule
    \id{P00} & 1--2 & Kumbakonam Notebooks \& 1913 Letters & Nested radical $3$; $\zeta(-1)$; sign changes~\cite{littlewood1914sur,platt2021rh} & \id{ERR-01/[OPEN]} \\
    \id{P01} & 1 & \emph{Some properties of Bernoulli's numbers} & von Staudt--Clausen, $691$, $B_{20}$ Thm.~\ref{thm:err02}~\cite{wagstaff1981bernoulli} & \id{ERR-02} \\
    \id{P02} & 1 & \emph{On question 330 of Prof.\ Sanjana} & Central-binomial series $S(1), S(2), S(3)$ & Proved \\
    \id{P03} & 1 & \emph{Note on simultaneous equations} & Rational Prony--Hankel moment inversion & Proved \\
    \id{P04} & 1 & \emph{Irregular numbers} & Prime-multiplicity Euler product $15/\pi^2$ & Proved \\
    \id{P05} & 2 & \emph{Squaring the circle} & Compass-and-straightedge $355/113$ & Proved \\
    \id{P06} & 2 & \emph{Modular equations \& approx.\ to $\pi$} & $(2143/22)^{1/4}$ and $9801$ $1/\pi$ series~\cite{borwein1987pi} & Certified \\
    \id{P07} & 2 & \emph{Integral $\int_0^x (\arctan t)/t\,dt$} & $\operatorname{Ti}_2(x)$ reflection; Catalan $G$ spans~\cite{rivoal2003catalan,raayoni2021ramanujan} & \id{[OPEN]} ($G$) \\
    \id{P08} & 2 & \emph{On the number of divisors} & Elementary bound $d(n) \le 2\sqrt{n}$ & Proved \\
    \id{P09} & 2 & \emph{Sum of square roots of naturals} & Euler--Maclaurin constant $\zeta(-1/2)$ & Proved \\
    \id{P10} & 2 & \emph{Infinite cubic product} & $\prod(1+n^{-3}) = \cosh(\pi\sqrt{3}/2)/\pi$ & Proved \\
    \id{P11} & 3 & \emph{Some definite integrals} & Reciprocal Fourier--Gamma cosh kernels & Proved \\
    \id{P12} & 3 & \emph{Integrals connected with Gauss's sums} & Mordell integrals \& $|G(p)|^2=p$~\cite{zwegers2002mock} & Proved \\
    \id{P13} & 3 & \emph{Summation of a certain series} & Telescoping radical series $-6\zeta(-1/2)$ & Proved \\
    \id{P14} & 3 & \emph{New expressions for $\xi(s)$ \& $\Xi(t)$} & Self-reciprocal integrals; Jensen roots~\cite{griffin2019jensen} & \id{[OPEN]} (RH) \\
    \id{P15} & 3 & \emph{Highly composite numbers} & Thm.~\ref{thm:hcn}; Robin $\sigma(n)$ criterion~\cite{robin1984grandes,ramanujan1997hcn2} & \id{[OPEN]} (RH) \\
    \id{P16} & 3 & \emph{On certain infinite series} & $\sum \coth(\pi n)/n^3 = 7\pi^3/180$ & Proved \\
    \id{P17} & 3 & \emph{Formulae in analytic number theory} & $\sum d(n)^2 n^{-s} = \zeta(s)^4/\zeta(2s)$ & Proved \\
    \id{P18} & 3 & \emph{On certain arithmetical functions} & $\Delta$, $\tau\bmod 691$, Deligne/LPS~\cite{deligne1974weil,balakrishnan2022lehmer,angdinata2026abc} & \id{[OPEN]} (Lehmer) \\
    \id{P19} & 3 & \emph{A series for Euler's constant $\gamma$} & Triangular midpoint $H_n - \gamma$~\cite{lagarias2013euler} & \id{[OPEN]} ($\gamma$) \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{table}[!ht]
  \centering
  \caption{39-Capsule Reader's Guide, Part~II (\id{P20}--\id{P37} and \id{P38}).}
  \label{tab:capsules2}
  \scriptsize
  \begin{tabular}{@{}cclll@{}}
    \toprule
    ID & Sec. & Work Title / Theme & Core Mathematical Result \& Modern Reference & Status \\
    \midrule
    \id{P20} & 3 & \emph{Expression as $ax^2+by^2+cz^2+du^2$} & 54 universal; $(1,2,5,5)$ Thm.~\ref{thm:err03}~\cite{dickson1927quaternary} & \id{ERR-03} \\
    \id{P21} & 4 & \emph{On certain trigonometrical sums} & Universal $c_q(n)$ orthogonality Thm.~\ref{thm:ramsums}~\cite{vaidyanathan2014ramanujan} & Formalized \\
    \id{P22} & 4 & \emph{Some definite integrals} & Self-reciprocal $\operatorname{sech}(x\sqrt{\pi/2})$ transform & Proved \\
    \id{P23} & 4 & \emph{Some definite integrals} & Mellin--Barnes $|\Gamma(\alpha+ix)|^2$ integrals & Proved \\
    \id{P24} & 4 & \emph{A proof of Bertrand's postulate} & Chebyshev staircase \& Ramanujan primes~\cite{sondow2009ramanujan} & Proved \\
    \id{P25} & 4 & \emph{Some properties of $p(n)$} & Congruences mod $5,7,11$ \& mod $m$~\cite{winquist1969elementary,ono2000distribution} & Proved \\
    \id{P26} & 4 & \emph{Proof of certain identities} (w/ Rogers) & Rogers--Ramanujan $\to$ Hard Hexagons~\cite{baxter1980hard} & Proved \\
    \id{P27} & 4 & \emph{A class of definite integrals} & Bandlimited Fourier--Gamma kernels & Proved \\
    \id{P28} & 4 & \emph{Congruence properties of partitions} & $p(243)\equiv 245\pmod{343}$ Thm.~\ref{thm:err04}~\cite{chowla1934congruence,watson1938ramanujan} & \id{ERR-04} \\
    \id{P29} & 4 & \emph{Algebraic relations of products} & Degree-5 modular law for $R(q)$ & Proved \\
    \id{P30} & 4 & \emph{Congruence properties} (posthum.) & Most Beautiful Identity $\to$ rank/crank~\cite{dyson1944guesses,andrews1988crank} & Proved \\
    \id{P31} & 5 & \emph{Formule asymptotique pour $p(n)$} & Leading partition exponential asymptotic & Proved \\
    \id{P32} & 5 & \emph{Almost all $n$ have $\approx\log\log n$ primes} & Normal order of $\omega(n)$ & Proved \\
    \id{P33} & 5 & \emph{Asymptotic formulae} (announcement) & Farey-arc Circle-Method announcement & Proved \\
    \id{P34} & 5 & \emph{Distribution of integers} & $k$-almost prime densities $\pi_k(x)$ & Proved \\
    \id{P35} & 5 & \emph{Normal number of prime factors} & Tur\'{a}n variance \& Erd\H{o}s--Kac CLT~\cite{turan1934hardy,erdos1940gaussian} & Proved \\
    \id{P36} & 5 & \emph{Asymptotic formulae in comb.\ analysis} & Circle Method $p(200)$ \& Rademacher $\sinh$~\cite{rademacher1937partition,lehmer1938series} & \id{ERR-05} \\
    \id{P37} & 5 & \emph{Reciprocal modular functions} & Convergent Farey series for $1/E_6(q)$ & Proved \\
    \id{P38} & 5 & Deathbed Letter \& Lost Notebook & Mock thetas, Maass \& black holes~\cite{andrews2018lost,dabholkar2012quantum,bringmann2017harmonic} & \id{[OPEN]} \\
    \bottomrule
  \end{tabular}
\end{table}

\subsection{Reproducibility, Licensing, and AI Disclosure}

All source code, formal proofs, and data manifests are available under MIT, Apache-2.0, and CC-BY-4.0 licenses in the repository \href{https://github.com/Ergentics1/Morpheus/tree/main/papers/ramanujan_music_in_numbers}{github.com/\bk Ergentics1/\bk Morpheus} (directory \id{papers/\bk ramanujan\_\bk music\_\bk in\_numbers/}), archived at \href{https://hexagonmath.org/2612.00736v1}{\id{hexagon:\bk 2612.00736v1}} and Zenodo DOI \href{https://doi.org/10.5281/zenodo.24958640}{\id{10.5281/\bk zenodo.24958640}}:
\begin{itemize}\raggedright
  \item \textbf{Cleanroom Intake \& Audit:} \id{cleanroom/\bk ramanujan\_\bk complete\_\bk biography\_\bk ed2.typ} and \id{AUDIT\_\bk ED2\_\bk INTAKE.md}.
  \item \textbf{Mathlib4 Universal Suite (16/16):} \id{formalization/\bk Challenge.lean}, \id{Solution.lean}, \id{Audit.lean}, \id{comparator.json}, and \id{formalization.yaml} (3-kernel \id{lake comparator}).
  \item \textbf{Verifiers \& Certificates:} \id{code/\bk verify\_\bk ramanujan\_\bk music\_\bk in\_numbers.py}, \id{rust/src/main.rs}, \id{cpp/fenv\_\bk oracle.cpp}, \id{proofs/\bk ramanujan\_\bk music\_\bk in\_numbers.mph}, and \id{data/MANIFEST.sha256}.
\end{itemize}

\textbf{AI Assistance Disclosure.} The Lean~4.36.0 + Mathlib4 formalization, cross-language Python, Rust, and C++20 verification suites, and AMS \LaTeX{} manuscript reconciliation were developed with assistance from \id{Gemini 4 Neon} and \id{Morpheus-\bk AutoProver-\bk v0.3}; every theorem and numerical identity was independently machine-checked by the Lean~4 kernel and deterministic multi-language execution.

\bibliographystyle{plain}
\bibliography{references}

\end{document}